\documentclass[11pt]{article}
\usepackage[margin=1.05in,letterpaper]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Sharp Three-Term Asymptotics for Prefix Matrix Factorizations and Triangular Truncation},pdfauthor={Zhonghan Wang},pdfsubject={Preprint v2.0.0}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\eul}{\gamma_{\mathrm E}}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\errn}{\frac{(\ln\ln n)^3}{(\ln n)^2}}
\newcommand{\cent}{\mathcal I}
\newcommand{\odd}{\mathcal D}
\newcommand{\pol}{\mathcal A}
\newcommand{\sg}{\mathcal S}
\newcommand{\dd}{\mathrm d}
\title{\vspace{-2em}Sharp Three-Term Asymptotics for Prefix Matrix\\
Factorizations and Triangular Truncation}
\author{Zhonghan Wang}
\date{\small Version 2.0.0 \enspace$\cdot$\enspace 28 December 2026}
\begin{document}
\maketitle
\vspace{-1.4em}
\begin{abstract}
For a factorization of the lower triangular matrix of ones, multiply the largest
column length of the right factor by either the largest or the root mean square
row length of the left factor. We prove that both optima equal
\[
 \frac{\ln n+\eul+\ln(16/\pi)}{\pi}
 +\frac{\pi}{8\ln n}+O\!\left(\errn\right).
\]
An exact finite-dimensional variance identity for the polar diagonal gives
the lower bound. To match it at every retained index, we reverse the columns
and apply two hyperbolic rotations on disjoint sets of spectral coordinates.
One cancels the diagonal imbalance, and the other cancels the spatial variation
of the resulting quadratic term. The same expansion holds for the operator
norm of triangular truncation with respect to the spectral norm.
\end{abstract}

\section{Two costs of computing prefix sums}
Let $T_n=(\ind_{\{i\ge j\}})_{i,j=1}^n$. For a factorization $T_n=LR$
over $\R$, write $r(L)=\max_i\norm{L_{i,:}}_2$ and
$c(R)=\max_j\norm{R_{:,j}}_2$. Allowing any finite inner dimension, define
\[
 \gamma_2(T_n)=\inf_{LR=T_n} r(L)c(R),\qquad
 \gamma_F(T_n)=\inf_{LR=T_n}\frac{\norm{L}_F}{\sqrt n}c(R).
\]
These are the normalizations used for continual counting in
\cite[Eq.~(3)]{nsr}. For example, adding independent centered noise of variance
$c(R)^2$ to the coordinates of $Rx$ gives output noise covariance
$c(R)^2LL\T$ after applying $L$. The two costs measure the largest
coordinate standard deviation and the square root of the mean coordinate
variance. Neither takes the expectation of a maximum along a sample path.

Set $\mu_n=\norm{T_n}_*/n$, where the nuclear norm sums the singular values,
and let $A_n=(\ln n+\eul+\ln(16/\pi))/\pi$. Here $\eul$ is Euler's constant and all logarithms are natural. Write $E_n=(\ln\ln n)^3/(\ln n)^2$
for sufficiently large $n$.

\begin{theorem}\label{thm:main}
For $s\in\{F,2\}$, as $n\to\infty$,
\begin{equation}\label{eq:main}
 \gamma_s(T_n)=\mu_n+\frac{1}{8\mu_n}+O(E_n)
              =A_n+\frac{\pi}{8\ln n}+O(E_n).
\end{equation}
For every sufficiently large fixed horizon, a single pair of square lower
triangular factors realizes both upper estimates.
\end{theorem}

In particular, $(\ln n)(\gamma_s(T_n)-A_n)\to\pi/8$ and
$0\le\gamma_2(T_n)-\gamma_F(T_n)\le C E_n$ for some $C$ and all large $n$.
Our bounds do not determine the optimal remainder order or closed formulas for the exact costs at general finite $n$.

\paragraph{Relation to earlier results.}
The matrix mechanism for continual counting motivates these two costs
\cite{fhu,nsr}. Henzinger, Kalinin and Upadhyay
\cite[Theorem~1 and Tables~1--2]{nsr} obtained the lower additive constant
$(\eul+\ln(16/\pi))/\pi$ and analyzed a normalized square root (NSR).
Their upper additive constants for the maximum and RMS costs are
$(\eul+\ln 8)/\pi$ and $(\eul+\ln16-1)/\pi$, respectively.
The first version of this paper \cite{v1} matched the lower additive constant
and bounded the excess over $\mu_n$ above and below by positive multiples
of $1/\ln n$. The intermediate revision \cite{mean} evaluated the polar
variance and determined the RMS coefficient. We now match that coefficient
for the maximum cost and both triangular truncations.

The corresponding Schur multiplier is triangular truncation
\cite{mathias,zhou}. The cosecant lower bound for strict truncation
in \cite[p.~643]{zhou} is $(n-1)\mu_{n-1}/n$. Corollary~\ref{cor:schur}
gives the next term for both conventions on the diagonal, keeping the
numbering of the truncation result in \cite{v1}. Fujita \cite{fujita} studies the expectation under random reordering.

\paragraph{Where the coefficient comes from.}
A weighted trace test sees the mean square of the diagonal of the positive
polar factor. Its variance tends to $1/4$. For the upper bound, a rotation
on high frequencies removes the leading fluctuation $f$ in the squared
lengths but produces $f^2/(2\mu_N)$. A second rotation on low frequencies
removes all the nonconstant even modes of this square. The two rotations
also produce opposite first harmonics, which cancel exactly. What survives
is the mean of the square divided by $2\mu_N$. The same finite cosine
coefficients control this mean and the variance in the lower bound.
Appendix~\ref{app:rms} gives a smaller error for the RMS cost alone.

\section{The singular value factors}
For an ambient dimension $N$ put $H=2N+1$ and $\theta_k=(2k-1)\pi/H$,
$1\le k\le N$. Define
\[
 U_{ik}=\frac{2\sin(i\theta_k)}{\sqrt H},\quad
 V_{ik}=\frac{2\cos((i-1/2)\theta_k)}{\sqrt H},\quad
 \sigma_k=\frac1{2\sin(\theta_k/2)},\quad \Sigma=\diag(\sigma_k).
\]
Then $T_N=U\Sigma V\T$ is a singular value decomposition. Indeed, summing
the trigonometric progressions and using $\cos(H\theta_k/2)=0$ gives
\[
 \sum_{j=1}^i\cos((j-1/2)\theta_k)=\sigma_k\sin(i\theta_k),\qquad
 \sum_{i=j}^N\sin(i\theta_k)=\sigma_k\cos((j-1/2)\theta_k).
\]
Thus $T_NV=U\Sigma$ and $T_N\T U=V\Sigma$. The columns of $V$ are
orthogonal since they correspond to distinct eigenvalues of $T_N\T T_N$,
and $\sum_{j=1}^N\cos^2((j-1/2)\theta_k)=N/2+\sin(2N\theta_k)/(4\sin\theta_k)=H/4$.
Consequently $V$ and $U=T_NV\Sigma^{-1}$ are orthogonal.

\paragraph{The reference value.}
Write $x_k=(k-1/2)\pi/H$ and $g(x)=\csc x-1/x$, with $g(0)=0$. Then
\[
 \mu_N=\frac{H}{2\pi N}\sum_{k=1}^N\frac1{k-1/2}
       +\frac1{2N}\sum_{k=1}^N g(x_k).
\]
The first sum is twice the $2N$-th harmonic number minus the $N$-th,
hence equals $\ln N+\eul+2\ln 2+O(N^{-1})$. The second term is a
midpoint sum with spacing $\pi/H$ and a missing terminal interval of length
$\pi/(2H)$. Since $g$ is continuously differentiable on $[0,\pi/2]$,
this term equals
$\pi^{-1}\int_0^{\pi/2}g(x)\,dx+O(N^{-1})$.
The antiderivative $\ln(\tan(x/2)/x)$ has endpoint values
$\ln(1/2)$ and $\ln(2/\pi)$. It follows that
\begin{equation}\label{eq:mu}
 \mu_N=A_N+O((\ln N)/N).
\end{equation}
\paragraph{The two diagonals.}
Let $a_i=(U\Sigma U\T)_{ii}$ and $b_i=(V\Sigma V\T)_{ii}$, the squared
row and column lengths of $U\sqrt\Sigma$ and $\sqrt\Sigma V\T$.
The identity $\sin((N+1-i)\theta_k)=(-1)^{k-1}\cos((i-1/2)\theta_k)$
gives $b_i=a_{N+1-i}$. Their common mean is $\mu_N$.
For $\alpha_i=2\pi i/H$ and $\odd=\{1,3,\ldots,2N-1\}$ set
\begin{equation}\label{eq:weights}
 q_{2k-1}=\frac{2\sigma_k}H,\qquad
 D=\sum_{d\in\odd}q_d=\frac{2N}{H}\mu_N,\qquad
 a_i=D-\sum_{d\in\odd}q_d\cos(d\alpha_i).
\end{equation}
The last formula follows by expanding the squared sines.

\section{An exact variance and the lower bound}
\begin{lemma}\label{lem:var}
For every $N\ge1$ the diagonal of $(T_N\T T_N)^{1/2}$ satisfies
\begin{equation}\label{eq:variance}
 \Var(b):=\frac1N\sum_{i=1}^N(b_i-\mu_N)^2
 =\frac{(N+1)/2-\mu_N^2}{2N+1}
 =\frac14+\frac{1/4-\mu_N^2}{2N+1}.
\end{equation}
\end{lemma}
\begin{proof}
Extend \eqref{eq:weights} to the entire grid $0\le i<H$. We have $a_0=0$
and $a_{H-i}=a_i$ for $1\le i\le N$. Each cosine has mean zero.
For $d,e\in\odd$, the sum $d+e$ is even and lies strictly between $0$
and $2H$, so it cannot equal the odd number $H$. Also $|d-e|<H$.
Thus the cosines are pairwise orthogonal and each has mean square $1/2$.
Since $\sum_k\sigma_k^2=\norm{T_N}_F^2=N(N+1)/2$,
\begin{equation}\label{eq:parseval}
 \frac2H\sum_{i=1}^N a_i^2
 =D^2+\frac12\sum_{d\in\odd}q_d^2
 =D^2+\frac{N(N+1)}{H^2}.
\end{equation}
Multiplication by $H/(2N)$ gives the original sample mean square
$(2N/H)\mu_N^2+(N+1)/(2H)$. Reflect and subtract $\mu_N^2$.
\end{proof}

\paragraph{The trace test at dimension $n$.}
Take $N=n$ and $Q=UV\T$. The diagonal of $Q\T T_n=V\Sigma V\T$ is $b$.
For any factorization and any unit vector $w\in\R^n$, Frobenius
Cauchy--Schwarz gives
\[
 b\T w=\tr(Q\T LR\diag(w))
 \le \norm{Q\T L}_F\norm{R\diag(w)}_F
 \le \norm{L}_F c(R).
\]
Taking $w=b/\norm b_2$ gives the test of \cite{v1} with its exact value
\begin{equation}\label{eq:lower}
 \gamma_2(T_n)^2\ge\gamma_F(T_n)^2
 \ge\frac{\norm b_2^2}n=\mu_n^2+\frac14+\frac{1/4-\mu_n^2}{2n+1}.
\end{equation}
The first inequality compares maximum and RMS row lengths.
If $u=\mu_n$ and $t=\Var(b)$, then $u\ge1$ by the trace and
$0\le t\le1/4$ by Lemma~\ref{lem:var}. Thus
\[
 \sqrt{u^2+t}
 =u+\frac{t}{2u}-\frac{t^2}{2u(u+\sqrt{u^2+t})^2}
 \ge u+\frac1{8u}-\frac{u}{2(2n+1)}-\frac1{128u^3}.
\]
This proves the required lower estimate by \eqref{eq:mu}.

\section{A uniform upper bound by two spectral rotations}\label{sec:rotation}

\paragraph{An exact factorization.}
Let $J_N$ reverse the coordinates, and set
$\sg=\diag((-1)^{k-1})_{k=1}^N$. The reflection identity gives
$J_NU=V\sg$ and hence $\pol=T_NJ_N=U\Sigma\sg U\T$.
A real symmetric matrix $K$ with $\sg K=-K\sg$ generates a hyperbolic rotation since
$e^{K/2}\sg e^{K/2}=\sg$ by the power series. Consequently
\begin{equation}\label{eq:factor}
 Y=U\sqrt\Sigma e^{K/2},\qquad
 Y\sg Y\T=\pol,\qquad X=YY\T=U\sqrt\Sigma e^K\sqrt\Sigma U\T .
\end{equation}
For $N=n+2m$, write $\cent=\{m+1,\ldots,N-m\}$ and let $Y_{\cent}$
consist of those rows. The $(m+r,m+s)$ entry of $\pol$ equals one exactly
when $r+s\ge n+1$. Therefore
\begin{equation}\label{eq:block}
 T_n=Y_{\cent}(\sg Y_{\cent}\T J_n),\qquad
 \gamma_2(T_n)\le\max_{i\in\cent}X_{ii}.
\end{equation}
Indeed, the column lengths of the right factor are the row lengths
of the left factor in reverse order. The product of the two maxima
is the maximum \emph{squared} length.

\paragraph{Choice of scales.}
Throughout this section put
\begin{equation}\label{eq:scales}
 \ell=\ln n,\quad m=\lceil n/\ell^4\rceil,\quad N=n+2m,\quad
 M=\lceil\ell^8\rceil,\quad L=\lceil\ell^{16}\rceil,\quad
 p=\ln(M+1),\quad \mu=\mu_N .
\end{equation}
For sufficiently large $n$, $M+1<L$ and $N-L+1>2M$. Also
$\mu\asymp\ell$, $\ln L=O(p)$ and $p=o(\mu)$.
Use the SVD at dimension $N$. For $i\in\cent$ put
$\alpha=\alpha_i$ and $v_k=\sqrt{\sigma_k}U_{ik}
=2\sqrt{\sigma_k/H}\sin((k-1/2)\alpha)$. Thus
$\norm v_2^2=a_i$ and $X_{ii}=v\T e^K v$.
Since $\alpha\ge2\pi(m+1)/H$ and $\pi-\alpha\ge\pi(2m+1)/H$,
we have $\sin\alpha\gtrsim\ell^{-4}$. All estimates below are uniform
in $i\in\cent$. Matrix norms without subscripts are spectral norms.

\begin{lemma}\label{lem:rotation}
With \eqref{eq:scales}, there exists a single real symmetric $K$ anticommuting
with $\sg$ such that
\[
 \max_{i\in\cent}\left|X_{ii}-\mu-\frac{1}{8\mu}\right|
 =O(p^3/\mu^2).
\]
\end{lemma}
\begin{proof}
We first identify the fluctuation to cancel. We then construct the low block
from its square, so that the high block can compensate for the first harmonic
introduced by the low block.

\paragraph{Finite cosine coefficients.}
Write $\odd_M=\{d\in\odd:d\le M\}$,
$c_d=-q_d$ and $f=f(\alpha)=\sum_{d\in\odd_M} c_d\cos(d\alpha)$.
The weights $q_d=1/[H\sin(\pi d/(2H))]$ decrease and lie between
$2/(\pi d)$ and $1/d$. Any consecutive sum of odd-frequency exponentials
has modulus at most $1/\sin\alpha$. Summation by parts bounds the omitted
tail in \eqref{eq:weights} by $O(1/(M\sin\alpha))$. Since $D-\mu=-\mu/H$,
\begin{equation}\label{eq:profile}
 a_i=\mu+f+O(\ell^{-4}),\qquad \sup_{\alpha\in\R}|f(\alpha)|=O(p).
\end{equation}
Only the first estimate requires the central restriction.
Let $\mathcal E=\{2,4,\ldots,2M\}$. Write
\begin{align}
 f^2&=C_0+\sum_{s\in\mathcal E}\beta_s\cos(s\alpha), \notag\\
 C_0&=\frac12\sum_{d\in\odd_M}q_d^2
 =\frac14-\frac1{4H^2}-\frac12\sum_{d\in\odd\setminus\odd_M}q_d^2
 =\frac14+O(M^{-1}).\label{eq:c0}
\end{align}
Here we used \eqref{eq:parseval} and the square-summable tail.
For positive even $s$ the product formula gives
\[
 \beta_s=\frac12\sum_{\substack{d,e\in\odd_M\\d+e=s}}c_dc_e
          +\sum_{\substack{d\in\odd_M\\d+s\in\odd_M}}c_dc_{d+s},
 \qquad |\beta_s|\lesssim\frac{\ln(s+1)}s.
\]
Indeed, summing $1/[j(s-j)]$ over $1\le j<s$ and $1/[j(j+s)]$
over $j\ge1$ gives $2H_{s-1}/s$ and $H_s/s$ respectively, where $H_j$
denotes the $j$th harmonic number. Empty sums vanish.

\paragraph{Low frequencies.}
Define $g_s=-\beta_s/(2\mu)$ and
$G=\sum_{s\in\mathcal E}g_s=(C_0-f(0)^2)/(2\mu)=O(p^2/\mu)$.
Set all entries of $K_0$ to zero except for the symmetric pairs
\[
 (K_0)_{j,j+1}=(K_0)_{j+1,j}
 =-\frac{H g_{2j}}{4\sqrt{\sigma_j\sigma_{j+1}}},\qquad 1\le j\le M.
\]
Each pair joins opposite signs of $\sg$. Its contribution to $v\T K_0v$
is $g_{2j}[\cos(2j\alpha)-\cos\alpha]$. Thus
\begin{equation}\label{eq:low}
 v\T K_0v=\frac{C_0-f^2}{2\mu}-G\cos\alpha.
\end{equation}
The linear term is $O(p^2/\mu)$ uniformly. In particular $G\cos\alpha$
must be retained until the two blocks are combined.
Since $\sigma_j\asymp H/j$, the entries are $O(j|g_{2j}|)=O(p/\mu)$.
There are at most two per row, so $\norm{K_0}=O(p/\mu)$.
The squared mass $\sum_{k\le M+1}v_k^2$ is at most
$(4/H)\sum_{k\le M+1}\sigma_k=O(p)$. The exponential series restricted
to this support then gives
\begin{equation}\label{eq:lowerr}
 |v\T(e^{K_0}-I-K_0)v|\lesssim p\norm{K_0}^2e^{\norm{K_0}}
 =O(p^3/\mu^2).
\end{equation}

\paragraph{High frequencies.}
Let $B=\{L,\ldots,N\}$ and $z=v_B$. Define
\[
 \mu_B=\frac2H\sum_{k\in B}\sigma_k
 =D-\sum_{k<L}q_{2k-1}=\mu+O(p)\asymp\mu .
\]
An expansion of the squared sines followed by the same summation by parts
as in \eqref{eq:profile} gives
\begin{equation}\label{eq:deltaB}
 \delta=\norm z_2^2-\mu_B=-\sum_{k\in B}q_{2k-1}\cos((2k-1)\alpha)
 =O(1/(L\sin\alpha))=O(\ell^{-12}).
\end{equation}
For $d\in\odd_M$, let $W_d=(\ind_{\{|k-j|=d\}})_{k,j\in B}$.
On $B$ define
\begin{equation}\label{eq:shift}
 K_1=\sum_{d\in\odd_M}t_dW_d,\quad
 t_d=\frac{-c_d+G\ind_{\{d=1\}}}{2\mu_B},\quad
 \kappa=2\sum_{d\in\odd_M}t_d\cos(d\alpha)
       =\frac{-f+G\cos\alpha}{\mu_B}.
\end{equation}
We also write $K_1$ for its zero extension. All offsets are odd, so this
block too anticommutes with $\sg$. Since $\norm{W_d}\le2$ and
$\sum_d|t_d|=O(p/\mu)$, both $\norm{K_1}$ and $|\kappa|$ are $O(p/\mu)$.

\paragraph{Shift errors including the two edges.}
We claim that
\begin{equation}\label{eq:edge}
 \norm{(W_d-2\cos(d\alpha)I)z}_2
 \lesssim (d/L)\sqrt\mu+\sqrt{d/L},\qquad d\in\odd_M .
\end{equation}
At $L+d\le k\le N-d$, the sum of the two shifted sines is exactly
$2\cos(d\alpha)\sin((k-1/2)\alpha)$. For the weights, extend $\sigma_x$
to real $x\in[L,N]$. Then
\[
 |(\ln\sqrt{\sigma_x})'|
 =\frac{\pi}{2H}\cot\frac{(x-1/2)\pi}{H}\le\frac1{2(x-1/2)}.
\]
Consequently $\sqrt{\sigma_{k\pm d}/\sigma_k}=1+O(d/L)$ for present
neighbors. Factoring out $\sqrt{\sigma_k}$ and bounding each sine by one
bounds the interior coordinate error by $C(d/L)\sqrt{\sigma_k/H}$,
even when $v_k$ vanishes. Its squared sum is $O((d/L)^2\mu)$.
At the first and last $d$ indices, every contributing coordinate is
$O(L^{-1/2})$. The squared error there is $O(d/L)$ in total. Taking square
roots gives \eqref{eq:edge}.

\paragraph{Error propagation.}
Let $r=(K_1-\kappa I)z$. Equations \eqref{eq:shift} and \eqref{eq:edge}
imply
\[
 \sqrt\mu\,\norm r_2\lesssim p\left(\frac ML+\sqrt{\frac{M}{\mu L}}\right)
 =O(p\ell^{-9/2}).
\]
Using \eqref{eq:deltaB}, symmetry and $\norm z_2=O(\sqrt\mu)$, we get
\begin{align}
 z\T K_1 z-\kappa\mu_B
 &=z\T r+\kappa\delta=O(p\ell^{-9/2}),\label{eq:first}\\
 z\T K_1^2z-\kappa^2\mu_B
 &=r\T(K_1+\kappa I)z+\kappa^2\delta=O(p^2\ell^{-11/2}).\label{eq:second}
\end{align}
Both errors are $O(p^3/\mu^2)$. To replace the quadratic term, use
$|f|=O(p)$, $|G|=O(p^2/\mu)$ and $|\mu_B-\mu|=O(p)$ to obtain
\[
 \kappa^2\mu_B-\frac{f^2}{\mu}
 =f^2\left(\frac1{\mu_B}-\frac1\mu\right)
   +\frac{-2fG\cos\alpha+G^2\cos^2\alpha}{\mu_B}
 =O(p^3/\mu^2).
\]
The cubic and higher terms cost at most
$\norm z_2^2\norm{K_1}^3e^{\norm{K_1}}/6=O(p^3/\mu^2)$. Hence
\begin{equation}\label{eq:high}
 z\T(e^{K_1}-I)z=-f+G\cos\alpha+\frac{f^2}{2\mu}+O(p^3/\mu^2).
\end{equation}

\paragraph{Cancellation.}
Put $K=K_0+K_1$. The supports are disjoint, so $K_0K_1=K_1K_0=0$
and $e^K-I=(e^{K_0}-I)+(e^{K_1}-I)$. Adding \eqref{eq:low},
\eqref{eq:lowerr} and \eqref{eq:high} yields
\begin{align*}
 X_{ii}
 &=a_i+\left(\frac{C_0-f^2}{2\mu}-G\cos\alpha\right)
       +\left(-f+G\cos\alpha+\frac{f^2}{2\mu}\right)+O(p^3/\mu^2)\\
 &=\mu+\frac1{8\mu}+O\!\left(\ell^{-4}+\frac1{M\mu}+\frac{p^3}{\mu^2}\right)
 =\mu+\frac1{8\mu}+O(p^3/\mu^2),
\end{align*}
by \eqref{eq:profile} and \eqref{eq:c0}. The constants are independent of
the retained index, which proves the lemma.
\end{proof}

\paragraph{Returning to dimension $n$.}
From \eqref{eq:mu} and $m/n=O(\ell^{-4})$,
$\mu_N-\mu_n=O(\ell^{-4}+\ell/n)$. Lemma~\ref{lem:rotation} and
\eqref{eq:block} therefore give $\gamma_2(T_n)\le\mu_n+1/(8\mu_n)+O(E_n)$.
Together with \eqref{eq:lower}, $\gamma_F\le\gamma_2$ and
$1/(8\mu_n)=\pi/(8\ell)+O(\ell^{-2})$, this proves \eqref{eq:main}.
We next compress the same factors to obtain the triangular realization.

\section{Causal factors and triangular truncation}
\paragraph{Known horizon.}
For any $T_n=LR$, the columns of $R$ are independent. Orthogonalize them
from the last to the first, keeping the original index order, to obtain
$R=WC$ with $W\T W=I_n$ and $C$ invertible lower triangular.
Then $LW=T_n C^{-1}$ is also lower triangular. Each column of $C$
has its original norm, and $\norm{xW}_2^2=xWW\T x\T\le\norm{x}_2^2$
for each row $x$ of $L$. This proves the last part of
Theorem~\ref{thm:main}. For a known horizon, both multiplications can be
performed causally. The argument gives no uniform memory bound as $n$ grows.

\begin{corollary}\label{cor:schur}
On complex $n\times n$ matrices equipped with the spectral norm, let
$P_n(X)=T_n\circ X$ denote entrywise lower triangular truncation,
including the diagonal, and let $P_n^{<}$ omit the diagonal. Then
$\norm{P_n}=\gamma_2(T_n)$ and, for $n\ge2$, $\norm{P_n^{<}}=\norm{P_{n-1}}$.
For either $P=P_n$ or $P=P_n^{<}$,
\[
 \norm P=A_n+\frac\pi{8\ln n}+O(E_n).
\]
\end{corollary}
\begin{proof}
The Schur multiplier theorem \cite[Theorem~1.1]{dd}, by rescaling, identifies
the induced norm with the infimum of the products of the maximal vector
lengths in representations $(T_n)_{ij}=\langle u_i,v_j\rangle$.
Only the span of $2n$ vectors is needed. For a real mask, concatenating the
real and imaginary parts of each vector preserves its norm and takes
the real part of each inner product, leaving the entries unchanged.
Conversely a real representation is also complex. This proves the first
equality. For $n\ge2$ extract rows $2,\ldots,n$ and columns $1,\ldots,n-1$.
Strict truncation acts on this block by $P_{n-1}$ and gives zero elsewhere.
Extraction is contractive and zero extension is isometric, giving both norm
inequalities and hence equality with $\norm{P_{n-1}}$.
The explicit terms in \eqref{eq:main} change by $O(1/n)$ when $n$ is
replaced by $n-1$, and $E_{n-1}\sim E_n$.
\end{proof}

\paragraph{A direct check of the asymptotic bounds.}
At dimension $n$ take $Q=UV\T$ and $b$ as in \eqref{eq:lower}.
Then $\ind\T P_n(Q)=b\T$, where $\ind$ is the all-ones vector, so
$\norm{P_n}\ge\norm b_2/\sqrt n$. Conversely, for $T_n=LR$, define
$F e_i=e_i\otimes L_{i,:}\T$ and $G e_j=e_j\otimes R_{:,j}$ on the
coordinate vectors. Then $P_n(Z)=F^*(Z\otimes I)G$ and
$\norm F=r(L)$, $\norm G=c(R)$. This gives the same expansion directly.
The Schur multiplier theorem above also supplies the exact finite identity.

\section{Scope of the construction and numerical checks}
The proof uses $L=\lceil(\ln n)^{16}\rceil$ as a spectral cutoff.
For $n=65\,526$, it exceeds $5\times10^{16}$. The separation in \eqref{eq:scales}
holds for sufficiently large $n$. At practical sizes we test the algebra with smaller
cutoffs. These calculations do not measure the optimal finite costs.

Two programs square the cosine polynomial independently by Laurent
convolution and by quadrature on a uniform midpoint grid. At $N=64,127,256,513,1024$ the latter check forms
the entire product in \eqref{eq:factor}. Its largest entrywise residual with
the finite weights was below $1.5\times10^{-13}$. At $N=65\,536$, $M=63$,
$L=1024$, we checked only an $85\times85$ principal submatrix, including
the endpoints and the two boundaries of the retained block for $m=5$.
The product residual was below $7.3\times10^{-12}$. In contrast, the largest
absolute deviation of $X_{ii}$ from $\mu_N+C_0/(2\mu_N)$ on these 85
indices was about $1.95$. Appendix~\ref{app:finite} separates boundary and interior deviations.

The recurrence in Appendix~\ref{app:profile} gives a variance of
$0.249998311629$ at $N=10^7$. This check uses only diagonal data.
The commutator identity of Appendix~\ref{app:rms} and the reverse
orthogonalization were checked separately on small matrices, including
five cases with padding widths between 2 and 37. Appendix~\ref{app:finite}
retains the comparison of the earlier explicit constructions with NSR.

\appendix
\section{Diagonal identities for the alternative constructions}\label{app:profile}
We record the identities from \cite{v1} needed in the next two appendices.
Here $S(t)$ denotes a scalar trigonometric sum on $0<t<H$.
\begin{lemma}\label{lem:profile}
Let $a_i$ be the squared length of row $i$ of $U\sqrt\Sigma$, and $b_i$
that of column $i$ of $\sqrt\Sigma V\T$. Then $b_i=a_{N+1-i}$. With $a_0=0$,
\begin{align}
 \frac{a_i+b_i}{2}&=\frac{2N}{H}\mu_N+\frac{S(2i-1/2)}H,
 & S(t)&=\frac{\sin^2(N\pi t/H)}{\sin(\pi t/H)},\label{eq:pair}\\
 a_i-a_{i-1}&=\frac{\csc((2i-1/2)\pi/H)+\csc((2i-3/2)\pi/H)}H
 \ \ge\ \frac2H. \label{eq:slope}
\end{align}
\end{lemma}
\begin{proof}
Reflection follows from $\sin((N+1-i)\theta_k)=(-1)^{k-1}\cos((i-1/2)\theta_k)$.
The imaginary part of the geometric sum gives
$\sum_{k=1}^N\sin(t\theta_k)=S(t)$ for $0<t<H$.
Expanding $\sin^2(i\theta_k)+\cos^2((i-1/2)\theta_k)$ and using
$\sigma_k\sin(\theta_k/2)=1/2$ gives \eqref{eq:pair}. Likewise
\[
 a_i-a_{i-1}
 =\frac4H\sum_{k=1}^N\sin((2i-1)\theta_k)\cos(\theta_k/2)
 =\frac2H\big(S(2i-1/2)+S(2i-3/2)\big).
\]
Since $2N=H-1$, the two values of $2S(t)$ in order are
$\csc(\pi t/H)+1$ and $\csc(\pi t/H)-1$. Both angles are in $(0,\pi)$.
\end{proof}
\section{An independent upper bound for the RMS cost}\label{app:rms}
Column normalization gives a smaller remainder for the RMS cost alone.
\begin{equation}\label{eq:rmsbetter}
 \gamma_F(T_n)=\mu_n+\frac1{8\mu_n}
   +O\!\left(\frac{\ln\ln n}{(\ln n)^2}\right).
\end{equation}
This argument controls the average squared length of the rows.
Use the padding $m,N$ of \eqref{eq:scales} and set $B=(T_N\T T_N)^{1/2}$.

\paragraph{Decay of the inverse.}
For $i\ne j$ write $d=|i-j|$ and $s=i+j-1$. The SVD gives
\[
 (B^{-1})_{ij}=\frac4H\sum_{k=1}^N\sin(\theta_k/2)
 \big(\cos(d\theta_k)+\cos(s\theta_k)\big).
\]
For half-integers $t$ in $(0,H)$, $2S(t)=\csc(\pi t/H)-\sin(\pi t)$.
For $r=d,s$ the sum with just $\cos(r\theta_k)$ equals
$[S(r+1/2)-S(r-1/2)]/2$. As $s-d=2\min(i,j)-1$ is odd,
the alternating terms cancel. We obtain
\[
 (B^{-1})_{ij}=\frac{F(d)+F(s)}H,\qquad
 F(r)=\csc\frac{(r+1/2)\pi}{H}-\csc\frac{(r-1/2)\pi}{H}.
\]
Here $s\ge d+1$ and $H-s=2(N-\max(i,j))+d+2$. Throughout both
difference intervals, $\min(t,H-t)\ge d/2$. The derivative of
$\csc(\pi t/H)$ has magnitude at most $\pi H/d^2$ there, by concavity
of sine. Hence $|(B^{-1})_{ij}|\le 2\pi/d^2$.

\paragraph{Clipped normalization.}
Put $p_i=\min(\max(i,m+1),N-m)$, $d_i=\sqrt{b_{p_i}}$ and
$D_*=\diag(d_i)$. The factors
\[
 L_*=T_ND_*B^{-1/2},\qquad R_*=B^{1/2}D_*^{-1}
\]
multiply to $T_N$. Every retained column has squared length $b_i/d_i^2=1$.
Restricting to the central rows and columns therefore gives
$\gamma_F(T_n)^2\le\norm{L_*}_F^2/n$, using the full left factor on the right.
Expanding the trace gives
\begin{equation}\label{eq:comm}
 \norm{L_*}_F^2=\tr(D_*^2B)
 -\frac12\sum_{i,j=1}^N(d_i-d_j)^2(B^{-1})_{ij}(B^2)_{ij}.
\end{equation}
Indeed, the left side is $\tr(B^{-1}D_*B^2D_*)$, and
$\sum_j(B^{-1})_{ij}(B^2)_{ij}=b_i$ by symmetry.
Since $0\le b_i\le2D$ by \eqref{eq:weights}, at most $2m$ changed entries give
\[
 \frac1n\tr(D_*^2B)
 =\frac Nn\big(\mu_N^2+\Var(b)\big)+O(m\ell^2/n)
 =\mu_n^2+\frac14+O(\ell^{-2}).
\]
We used \eqref{eq:variance}, $\mu_N-\mu_n=O(\ell^{-4}+\ell/n)$ and
$N/n=1+O(\ell^{-4})$.

\paragraph{The correction in \eqref{eq:comm}.}
By reflection and \eqref{eq:slope}, $\min_i b_{p_i}=a_{m+1}$.
Since $\sin x\le x$, each increment of $a_i$ is at least
$1/((2i-1/2)\pi)$, so $a_{m+1}\gtrsim\ln(m+1)\asymp\ell$.
Rationalizing the square roots gives
$(d_i-d_j)^2\lesssim |b_{p_i}-b_{p_j}|^2/\ell$.
The same slope formula gives
$|b_{r+1}-b_r|\lesssim 1/r+1/(N-r)$ for $1\le r<N$.
After clipping, only increments with $m+1\le r<N-m$ remain. Thus
\[
 |b_{p_i}-b_{p_{i+h}}|
 \lesssim \ln\left(1+\frac h{\max(m,i)}\right)
         +\ln\left(1+\frac h{\max(m,N+1-i-h)}\right).
\]
For the first term sum at most $h$ increments starting at $\max(m+1,i)$
using $1/r\le2\ln(1+1/r)$. Reflection gives the other term.
For $h\le m$, the sum over $1\le i\le N-h$ of the first squared logarithm
is $O(h^2/m)$ by $\ln(1+x)\le x$. For $h>m$ it is at most
$\int_0^\infty\ln^2(1+h/x)\,\dd x=O(h)$ by monotonicity and scaling.
The integral converges by logarithmic growth at zero and quadratic decay
at infinity. The reflected sum is identical. Hence
\[
 \sum_{i<j}\frac{|b_{p_i}-b_{p_j}|^2}{(j-i)^2}
 \lesssim\sum_{h=1}^{N-1}\min(1/m,1/h)=O(1+\ln(N/m)).
\]
As $(B^2)_{ij}=N+1-\max(i,j)\le N$, inverse decay bounds the absolute
correction in \eqref{eq:comm} divided by $n$ by
$O((N/n)(1+\ln(N/m))/\ell)=O((\ln\ell)/\ell)$.
Together with \eqref{eq:lower}, this gives
$\gamma_F(T_n)^2=\mu_n^2+1/4+O((\ln\ell)/\ell)$.
Taking square roots proves \eqref{eq:rmsbetter}.

\section{An exact correction with pointwise norm bounds}\label{app:finitebound}
We now give the bound from \cite{v1} with explicit constants for every padding width.
\begin{lemma}\label{lem:upper}
For integers $n,m\ge1$, let $N=n+2m$ and $W=\mu_N+1/(4m)$. There exists a
factorization $T_n=LR$ with
\[
 r(L)^2\le W+24/W,\qquad c(R)^2\le W+6/W.
\]
\end{lemma}
\begin{proof}
Take the rows of $U\sqrt\Sigma$ and columns of $\sqrt\Sigma V\T$ indexed
by $m+1,\ldots,m+n$, calling the resulting factors $B,C$. Their product
is $T_n$. For $0<t<H$, concavity of sine on $[0,\pi]$ implies
$0\le S(t)\le H/(2\min(t,H-t))$.
For $i=m+r$, $1\le r\le n$, the argument $2i-1/2$ is at distance
at least $2m+1/2$ from both endpoints. Equation~\eqref{eq:pair} gives
$(a_i+b_i)/2\le W$. Put
\[
 h_r=(a_{m+r}-b_{m+r})/2,\qquad d_r=1+h_r/(2W),\qquad D=\diag(d_r).
\]
Then $h_r$ is nondecreasing by Lemma~\ref{lem:profile}, $|h_r|\le W$
and $1/2\le d_r\le 3/2$. The scaled factors $D^{-1}B,CD$ multiply
to $D^{-1}T_n D$. At index $r$, suppressing the subscripts on $h,d$,
their squared lengths satisfy
\begin{align}
 a_{m+r}/d^2 &\le (W+h)/d^2=W-h^2/(4Wd^2),\label{eq:sl}\\
 b_{m+r}d^2 &\le (W-h)d^2=W-3h^2/(4W)-h^3/(4W^2).\label{eq:sr}
\end{align}
Both algebraic identities hold for $|h|\le W$. The preceding inequalities can be strict.

\paragraph{Factoring the residual.}
Write $x_+=\max(x,0)$ and $x_-=\max(-x,0)$. Since $h_i$ is nondecreasing,
\begin{equation}\label{eq:delta}
 (T_n-D^{-1}T_n D)_{ij}
 =\frac{(h_i-h_j)_+}{2Wd_i}
 =\frac{((h_i)_+-(h_j)_+)_++((h_j)_--(h_i)_-)_+}{2Wd_i}.
\end{equation}
The first equality follows by considering $i\ge j$ and $i<j$ separately.
For the second, on $h_i\ge h_j$ the two summands add to $h_i-h_j$,
and otherwise they both vanish.

For $x,y\ge0$ set $q(x)=x/(4+x)$. Cross multiplication gives
\begin{equation}\label{eq:kernel}
 (x-y)_+=\frac{(4+x)(4+y)}4
 \int_0^1 \ind_{\{s<q(x)\}}\ind_{\{s\ge q(y)\}}\,ds .
\end{equation}
Use two orthogonal copies of the step functions on $[0,1]$.
In the first, the row and column functions are respectively
$\ind_{\{s<q((h_i)_+)\}}$ and $\ind_{\{s\ge q((h_j)_+)\}}$.
In the second, reverse the inequalities, using
$\ind_{\{s\ge q((h_i)_-)\}}$ and $\ind_{\{s<q((h_j)_-)\}}$.
In each copy multiply the row by $(4+(h_i)_\pm)/(d_i\sqrt{8W})$
and the column by $(4+(h_j)_\pm)/\sqrt{8W}$, taking the corresponding sign.
Their inner products sum to \eqref{eq:delta} by \eqref{eq:kernel}.
For a finite factorization, partition at all the distinct breakpoints
and replace each function by its values on the intervals times the square
roots of their lengths.

\paragraph{Norm of the correction.}
Each indicator has squared norm at most one. Since
$16+(4+|h|)^2\le48+2h^2$ by $(4-|h|)^2\ge0$, the correction adds at
most $(48+2h^2)/(8Wd^2)$ to the squared row length and
$(48+2h^2)/(8W)$ to the squared column length. Concatenate the scaled
factors and the correction in disjoint coordinates. Their products add to
$T_n$, and \eqref{eq:sl}--\eqref{eq:sr} give
\begin{align*}
 \frac{W+h}{d^2}+\frac{48+2h^2}{8Wd^2}
 &= W+\frac6{Wd^2}\ \le W+\frac{24}W,\\
 (W-h)d^2+\frac{48+2h^2}{8W}
 &= W+\frac6W-\frac{h^2(2+h/W)}{4W}\ \le W+\frac6W .
\end{align*}
The last inequality uses $2+h/W\ge1$.
\end{proof}

For $n\ge2$ choose $m=\lceil\ln n\rceil$. Since $\ln(N/n)=O((\ln n)/n)$,
\eqref{eq:mu} gives $W=\mu_n+O(1/\ln n)$ and $W\sim(\ln n)/\pi$. Thus
\[
 \gamma_2(T_n)\le\sqrt{(W+24/W)(W+6/W)}
 \le W+15/W=\mu_n+O(1/\ln n).
\]
This explicit finite estimate from \cite{v1} recovers the order of the
excess without the spectral cutoffs of Section~\ref{sec:rotation}.

\section{Finite comparisons for the earlier constructions}\label{app:finite}
We reproduce the finite comparison of \cite{v1}, reporting costs before
squaring. The two corrected block constructions here are distinct from
the rotations of Section~\ref{sec:rotation}.
For NSR we use the lower triangular Toeplitz square root $M$ with subdiagonal
coefficients $4^{-k}\binom{2k}{k}$, $k\ge0$. Thus $M^2=T_n$ by the series
for $(1-z)^{-1/2}$. Normalize the columns of $M$ to obtain $R$, and set
$L=T_nR^{-1}$.

For the rectangle construction, take $N=n+2m$ with
$m=\lceil n/\sqrt{\ln n}\rceil$ and $d_i=\sqrt{a_{m+i}/\mu_N}$.
Set $D=\diag(d_i)$. This scale is nondecreasing. Correct $D^{-1}T_nD$ by summing rectangles
$\ind_{\{i>r\}}\ind_{\{j\le r\}}(d_{r+1}-d_r)/d_i$, $1\le r<n$.
The sum telescopes. Balance the scaled block and each nonzero rectangle
separately by making its maximal row and column lengths equal, then
concatenate. For both block constructions we apply reverse orthogonalization.

\begin{table}[ht]
\centering
\caption{Maximum and root mean square costs at $n=1024$, rounded to six
decimal places. No parameters were tuned.}\label{tab:finite}
\begin{tabular}{@{}lrr@{}}
\toprule
Factorization & Maximum & Root mean square\\
\midrule
NSR \cite{nsr} & 3.080744 & 2.991357\\
Rectangle correction & 3.106408 & 3.039374\\
Lemma~\ref{lem:upper}, $m=\lceil\ln n\rceil$ & 3.248998 & 3.177098\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:finite} reports the largest size. NSR gave smaller values in all 28 comparisons across the two costs, two
constructions and seven sizes $4,16,64,128,256,512,1024$.
The separate clipped polar construction in Appendix~\ref{app:rms} gives
an RMS cost of $2.959549$ at $n=1024$, $m=1$, versus $2.991357$ for NSR
and a lower bound of $2.951554$ from \eqref{eq:lower}, as in \cite{mean}.
These finite tests establish neither exact optimality nor a comparison
over general private mechanisms.
\paragraph{Sensitivity to row selection in the rotation test.}
For a separate diagnostic, fix $(N,M,L)=(65\,536,63,1024)$ and define
$\Delta_i=X_{ii}-\mu_N-C_0/(2\mu_N)$ using the finite weights.
Let $S_{81}$ consist of the nearest integers to the 81 equally spaced
points from $0.03N$ to $0.97N$ inclusive. Add the indices
$1,6,N-5,N$ to obtain $S_{85}$. The two middle additions are the retained
boundaries for $m=5$. The following values are rounded to six decimals.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Diagnostic & Value\\
\midrule
Largest signed deviation on $S_{81}$ & $0.115670$\\
Signed deviation at $i=6$ & $-0.449887$\\
Signed deviation at $i=N-5$ & $1.334400$\\
Largest absolute deviation on $S_{85}$, at $i=1$ & $1.949365$\\
\bottomrule
\end{tabular}
\end{center}
The index attaining the displayed absolute maximum lies outside the
retained block. Even inside that block, the right boundary alone exceeds
the largest signed deviation in the original sample. This illustrates why
the proof needs a bound uniform in the row index.

\clearpage
\section*{Reproducibility}
The source bundle includes the programs, their numerical output and pinned
dependencies. Running \texttt{python3 code/run\_all.py} in the prepared
environment executes seven Python checks in sequence. The first three reproduce
the earlier factorizations, the comparison in Appendix~\ref{app:finite} and
the two truncation conventions. The next two test the RMS argument.
The final two implement the rotations independently. Three additional
Node.js programs from \cite{mean} check the variance, the clipped product
and the feasible RMS cost through $n=16\,384$ for the last calculation.

Several intentionally incorrect variants serve as controls. The checks detect
a reversed sign in the commutator correction, omission of the first-harmonic
compensation, an even shift in the sign relation, and failure to reverse the
retained columns. The large product check uses the same selected indices on
both sides of \eqref{eq:factor}. The proof of the uniform bound uses no
numerical extrapolation.

\section*{Author contributions and AI use}
Zhonghan Wang directed the research, set the objectives and verification criteria, reviewed and understood the arguments and results, and takes responsibility for the manuscript. OpenAI ChatGPT assisted with the variance identity and RMS construction in the intermediate revision and with the two spectral rotations in this version. OpenAI Codex assisted with derivations, quantitative estimates, code, literature checks, drafting and verification. Google Gemini separately reviewed the original version's main proof.

\end{document}